\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={One quadratic integer on a quartic},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries One quadratic integer on a quartic}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
One variable ranging over quadratic integers from a fixed
decidable infinite field suffices to make solubility of a
ternary quartic undecidable with two ordinary integer variables.
We give an exact test for the effect of allowing denominators
in one of those integer variables.
An elliptic curve forces two possible levels, and failure of
integrality at every place over one prime forces the reciprocal
of that prime into the coefficient ring.
The construction also gives quaternary quartics.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.

\tableofcontents
\section{Introduction}

The sum of two quadratic integers can have degree four.
In \emph{One algebraic coordinate on a quartic} this sum
allows all other variables to be ordinary integers.
Here we use one square root and an integer quotient.
A pole of the quotient can destroy the reduction. The
following result identifies exactly when this happens.

Write \(\mathcal D_L=\{u\in L:u^2\in\Z\}\).
The domain includes ordinary integers and has decidable
membership when the algebraic field \(L\) does. For \(a>0\)
integral and \(r=0,1\), consider
\begin{equation}\label{eq:q}
 H=U^2-5rW^2-a+(Z-a^2)s,\qquad H(H+a^3)=Z^3.
\end{equation}
When \(r=0\) omit \(W\). The total degree in the unknowns
is four. A local integral point is called smooth if it has
a unit partial derivative.

\begin{restated}{th:q}
There is a decidable totally real infinite multiquadratic
field \(L\) with effective Northcott and a computable
increasing sequence of primes \(a_i\) such that for
\(a=a_i\), each \(r\) and every unital subring \(R\subseteq L\),
solubility with \(U,Z,W\) in \(L\) and \(s\) in \(R\)
is equivalent to halting of program \(i\) on zero or
\(1/a_i\in R\). The same equivalence holds with
\(U\in\mathcal D_L\) and \(Z=W=0\).
For every positive integer parameter the hypersurfaces
are smooth and geometrically integral, with real points,
smooth integral points at every prime and no affine line
factor over \(\mathbb C\).
\end{restated}

In particular, for \(R=\Z\) we can allow \(U\in\mathcal D_L\)
and require every other variable to be an ordinary integer.
The set of soluble positive parameters is many-one complete
among computably enumerable sets. This is a statement about
a particular decidable set of quadratic integers, with the
quadratic fields varying inside \(L\).

\paragraph{Related work.}
The representation theorem of Davis, Putnam, Robinson
and Matiyasevich~\cite{DPR,Mat} allows unrestricted
arity. The preprint of Sun and Xie~\cite{SX} treats four
natural or five ordinary integer unknowns.
Poonen~\cite{Poonen03} used elliptic curves with a selected
set of inverted primes in \(\Q\). Here the varying pole
is in a single coordinate. The descent uses a choice of
twist primes related to Mazur and Rubin~\cite[Lemma~2.10]{MR104}.
Bombieri and Zannier~\cite{BZ103} give the finite-height
property of multiquadratic fields. We recall the effective
bound and the elliptic calculation from the companion
paper so that this proof can be read separately.

\paragraph{A calculation.}
For \(a=73\), take \(p=33289=1+73\cdot456\).
Then \(U=\sqrt{2430097}\) and \(s=456\) work with
\(Z=W=0\), since \(2430097=73+73^2\cdot456\).
At the other prime \(97\), both \(73\) and \(33289\) are
squares, while five is a nonsquare. Figure~\ref{fig:q}
shows what happens over the single quadratic layer in
this example. The example checks the square classes, independently of the order in which the tower assigns its primes.

\begin{figure}[htbp]
\centering
\begin{tikzcd}[row sep=2em,column sep=5em]
 \Q \arrow[r,"{\sqrt{73\cdot33289}}"]\arrow[d,swap,"{a=97}"]&
 \Q(\sqrt{2430097})\arrow[d,"{a=97}"]\\
 \text{no point with integral }s\arrow[r]&
 \text{a point with }s=-1/97
\end{tikzcd}
\caption{The extension supplies the witness for 73 and
keeps 97 split. At 97 the pole already supplies a rational
point, and a point with integral \(s\) is still impossible
in the extension.}
\label{fig:q}
\end{figure}

\section{The field and the elliptic curve}\label{sec:elliptic104}
\subsection{A height bound for new elements}

The time at which an index enters a computably enumerable
set need not be bounded by a computable function of that
index. If a late entry forced the field to contain a
particular small square root, the proposed membership
algorithm could fail. The following bound allows us to decide
membership without knowing these entry times.

Write
\(K_{-1}=\Q\). At each stage \(n\ge0\) adjoin to \(K_{n-1}\)
the square roots of a finite list of positive integers
\(d_{n,1},\ldots,d_{n,k_n}\), obtaining \(K_n\). Empty lists
are allowed. Put \(L=\bigcup_n K_n\).

\begin{lemma}\label{lem:inertia103c}
Suppose the lists are computable by stage. At each nonempty stage
\(n\) suppose there is a finite set \(P_n\) of odd primes
\(p>2^n\) unramified in \(K_{n-1}\), such that
\[
 \big(v_p(d_{n,j})\bmod2\big)_{p\in P_n,\ 1\le j\le k_n}
              \quad\text{has rank }k_n\text{ over }\mathbb F_2 .
\]
Then \(L\) is a decidable subfield with effective Northcott,
and \(\mathcal O_L\) is decidable. For any
\(\alpha\in K_n\setminus K_{n-1}\) there is a \(p\in P_n\)
such that
\begin{equation}\label{eq:inertia103c}
                     p\le4\exp(4h(\alpha)),
\end{equation}
where \(h\) is the absolute logarithmic Weil height.
\end{lemma}

\begin{proof}
At an odd rational prime, adjoining square roots of units gives
at most an unramified extension of degree two. After that extension
it suffices to adjoin a square root of the uniformiser to obtain
all the remaining square roots. Thus at any prime in \(P_n\)
with a nonzero row, inertia in \(K_n/\Q\) has order two.
Its nonidentity element changes exactly the signs in that row.
It fixes \(K_{n-1}\). Since the rows span the whole sign space,
these elements generate \(\operatorname{Gal}(K_n/K_{n-1})\),
which has order \(2^{k_n}\). In particular some such element
\(\sigma\) moves \(\alpha\). The group over \(\Q\) is abelian,
so the same element belongs to inertia at every place over the
chosen \(p\).

Normalise the absolute values at \(v\mid p\) by \(|p|_v=p^{-1}\)
and use the usual local degree weights divided by \([K_n:\Q]\).
Since the ramification index is two,
\[
 |\alpha-\sigma\alpha|_v
 \le p^{-1/2}\max(1,|\alpha|_v)\max(1,|\sigma\alpha|_v).
\]
For a local integer this follows by reduction modulo the maximal
ideal. Otherwise apply that reduction to \(1/\alpha\) and use
\(|\sigma\alpha|_v=|\alpha|_v\).
At other finite places omit the factor \(p^{-1/2}\), and at
infinite places use 2 in its place. The product formula for the
nonzero difference gives
\[
              0\le\log2+2h(\alpha)-\tfrac12\log p .
\]
This proves \eqref{eq:inertia103c} even for nonintegral elements.

Given \(B\ge1\), choose \(n_0\) with \(2^{n_0}>4B^4\).
Every element of \(L\) of multiplicative height at most \(B\)
belongs to \(K_{n_0}\). This finite layer is computable.
For degrees \(d\le[K_{n_0}:\Q]\), the primitive integral
minimal polynomial of such an element has all coefficients
bounded by \(2^dB^d\), by expanding the product over its roots
and using the formula for the multiplicative height. Enumerate
these polynomials and test field membership and height at their
roots. The comparisons are effective since the multiplicative
height of an algebraic number is real algebraic. This gives
effective Northcott. For an arbitrary algebraic number take
a rational upper bound on its height in this algorithm.
Integrality is decided by its minimal polynomial.
\end{proof}

\subsection{A fixed elliptic curve}

Let \(\mathcal P\) be the primes \(p\equiv1\bmod24\) at
which two is not a cube. We will adjoin square roots of
positive integers supported on \(\mathcal P\).
The next argument is an explicit descent on the curve
\(27.\mathrm{a}4\) in the LMFDB~\cite{E104}.
It explains why this choice of primes works.

\begin{lemma}\label{lem:curve104}
Let \(M\) be any compositum of real quadratic fields
whose radicands are positive and supported on \(\mathcal P\).
Then the only affine \(M\)-points of
\[
                      \mathcal E:\quad y^2+y=x^3
\]
are \((0,0)\) and \((0,-1)\).
\end{lemma}

\begin{proof}
Write \(\alpha=\sqrt[3]{2}\) and \(K=\Q(\alpha)\).
For every positive squarefree \(d\) supported on
\(\mathcal P\), including \(d=1\), we first show that
\[
                      E_d:\quad V^2=U^3+16d^3
\]
has rank zero over \(\Q\). These are the quadratic
twists of \(E_1\), which is obtained from \(\mathcal E\)
by \(U=4x,\ V=4(2y+1)\).

For a rational affine point of \(E_d\) the element
\(b=U+2d\alpha\) has norm \(V^2\ne0\). We claim that
all its finite orders are even. There is just one prime
over two and one over three, by the Eisenstein polynomials
of \(\alpha\) and \(\alpha+1\) respectively. Both have
residue degree one. Each prime dividing \(d\) is inert,
since \(X^3-2\) remains irreducible there, and has
residue degree three. In all these cases use the norm.
At any other prime \(p\), a pole of \(U\) has even order
by the curve equation, and \(p\) is unramified.
If \(U\) is integral at \(p\), any prime over \(p\)
dividing \(b\) has \(\alpha=-U/(2d)\) in the residue
field. There is at most one such prime, of residue degree
one, because the discriminant of \(X^3-2\) is \(-108\).
The norm again suffices.

The Minkowski bound for \(K\) is at most
\((4/\pi)(6/27)\sqrt{108}<3\), and the unique ideal
of norm two is \((\alpha)\). Thus \(K\) has class number
one and \(b\) is a square times a unit of positive norm.
The unit rank is one. Modulo squares the positive-norm
units have at most two classes, since \(-1\) has negative
norm. The unit \(\alpha-1\) represents the nontrivial
class. Indeed its norm is one and at the prime above two
every unit square is one modulo \(\alpha^2\), whereas
\(\alpha-1\) is not.

To determine the local class of \(b\), use
\(d\equiv1\bmod8\) and choose \(\sqrt d\in\Q_2\).
Then \(x=U/(4d)\) and \(2y+1=V/(4d\sqrt d)\) give
a point of \(\mathcal E(\Q_2)\), and
\[
              b=d\alpha^4(1+\alpha^2 x).
\]
For \(x\) integral the last factor is one modulo
\(\alpha^2\). Otherwise \(v_2(x)=-2j<0\) by
\(y^2+y=x^3\). Removing the square factor
\(\alpha^2 2^{-2j}\) from \(1+\alpha^2x\) leaves
\[
                2^{2j}x+2^{2j}/\alpha^2\equiv1
                                         \pmod{\alpha^2}.
\]
This rules out the other unit class. Hence \(b\) is
a square in \(K\).

For completeness, let \(r_i\) be the three conjugates
of a square root of \(b\), choosing its sign so that
\(\prod_i r_i=-V\). Put
\(s=\sum r_i,\ w=\sum_{i<j}r_ir_j\), both rational.
Expansion gives
\[
           (U+z)^3+16d^3-(-V-sz)^2=z(z-w)^2 .
\]
The chord and tangent law therefore gives a rational half
of \((U,V)\) at \((U+w,-V-sw)\), including the case
\(w=0\). Every rational point is divisible by two.
Finite generation~\cite[Chapter VIII]{AEC} proves the
rank assertion.

At any finite multiquadratic layer, the rationalised
Mordell--Weil group of \(E_1\) decomposes into character
spaces for the elementary abelian Galois group. The
space for \(d\) comes from \(E_d(\Q)\) by the change
\((U,V)\mapsto(U/d,V/(d\sqrt d))\). Indeed the character
projection is a rational multiple of the signed sum of
conjugate points, and the sum transforms by that character.
All spaces thus vanish. There is no point of order two,
since the required cubic root has degree three. Each layer
embeds into \(\Q_2\). Good reduction of \(\mathcal E\)
at two injects its odd-order torsion into
\(\mathcal E(\mathbb F_2)\), of order three.
The two displayed points and the point at infinity
exhaust every layer.
\end{proof}

\subsection{Primes for the construction}

Put
\(K_*=\Q(\sqrt[3]{2},\zeta_{24})\), a Galois extension
unramified outside two and three. The cubic splitting field
has group \(S_3\). Its intersection with \(\Q(\zeta_{24})\)
is exactly \(\Q(\sqrt{-3})\), its maximal abelian subfield.
The two nonidentity elements fixing \(\Q(\zeta_{24})\)
in \(\operatorname{Gal}(K_*/\Q)\) form one conjugacy class.
It gives exactly \(\mathcal P\), since at a split cyclotomic
prime the cubic has a root precisely for trivial action on
its roots. In particular, we can choose a prime in
\(\mathcal P\) with any specified unit residues at finitely
many primes greater than three. We can also require it to
be one modulo any fixed positive integer coprime to those
primes. Indeed in a larger cyclotomic compositum the only
compatibility with the cubic splitting field is still at
\(\Q(\sqrt{-3})\). Apply Chebotarev~\cite{Cheb51}.

\section{One square root and one possible denominator}

\begin{theorem}\label{th:q}
There is a decidable infinite totally real multiquadratic
field \(L\) with effective Northcott and a computable
increasing sequence of primes \(a_i\) such that for
\(a=a_i\), \(r=0,1\) and any unital \(R\subseteq L\),
the following conditions are equivalent.
\begin{enumerate}
\item Program \(i\) halts on zero or \(1/a_i\in R\).
\item Equation~\eqref{eq:q} has a point with
\(s\in R,\ U\in\mathcal D_L,\ Z=W=0\).
\item Equation~\eqref{eq:q} has a point with \(s\in R\)
and every other coordinate in \(L\).
\end{enumerate}
For all positive integers \(a\), the two hypersurfaces
are smooth and geometrically integral, with real points,
smooth integral points at every prime and no affine line
factor over \(\mathbb C\).
\end{theorem}

\begin{proof}
Use \(\mathcal P\) of Lemma~\ref{lem:curve104}.
At stage \(j\) choose a prime \(a_j\in\mathcal P\)
larger than \(2^{j+5}\) and all primes previously used,
two modulo five and one modulo all previously used primes.
The congruences are possible by the cyclotomic argument
above. Five is a nonsquare modulo every label by reciprocity.
Then act once on each untreated \(i\le j\) seen to halt
within \(j\) steps. For each action choose a fresh prime
\(p\in\mathcal P\) above \(2^{j+5}\) and all previously
chosen primes, one modulo every assigned label. Adjoin
\(\sqrt{a_i p}\). This construction requires only
Chebotarev for selecting the primes.

Each \(p\) gives a separate row in the identity matrix
of Lemma~\ref{lem:inertia103c}. Thus the union \(L\)
has effective Northcott and decidable membership.
Infinitely many acceptances imply infinite degree.
For a label \(a\) never acted on, every radicand is a
unit square modulo \(a\). Indeed earlier primes are
squares by the congruences on \(a\) and reciprocity,
and later primes are one modulo \(a\). Hence \(a\)
splits completely in every finite layer.

At acceptance take \(U=\sqrt{ap}\), \(s=(p-1)/a\).
If \(1/a\in R\), use \(U=0,\ s=-1/a\) instead.
In both cases set \(Z=W=0\). This proves (i) implies
(ii), which implies (iii).

For the converse take a point as in (iii) at a
nonhalting input, and a finite multiquadratic layer \(K\)
containing it. Lemma~\ref{lem:curve104} applied to
\((Z/a^2,H/a^3)\) gives \(Z=0\) and
\[
       U^2-5rW^2=a(1+as-\epsilon a^2),\qquad
                                      \epsilon\in\{0,1\}.
\]
In any embedding \(K\hookrightarrow\Q_a\), integrality
of \(s\) would give order one on the right. The left
is a square or the unramified norm for five and cannot
have order one. Thus \(v_a(s)\le-1\) in every such embedding.

To deduce the assertion for a possibly nonnormal ring
\(R\), take the primitive integral minimal polynomial
\(b_0+b_1T+\dots+b_hT^h\) of \(s\), with \(b_0\ne0\).
All conjugates lie in \(\Q_a\), and their reciprocals
belong to \(a\Z_a\). By the elementary symmetric
functions, \(b_j/b_0\in a^j\Z_a\). Primitivity implies
\(a\nmid b_0\), and \(a\mid b_j\) for \(j\ge1\).
Hence
\[
           b_0/a=-\sum_{j=1}^h (b_j/a)s^j\in R .
\]
B\'ezout's identity yields \(1/a\in R\).

For real points take \(s=-1/a,\ U=Z=W=0\).
At \(l\nmid a\) this is integral over \(\Z_l\)
and the derivative in \(s\) is \(-a^5\).
At \(l\mid a\), take \(U=W=0,\ s=Z=1\) modulo \(l\).
Then \(H=1\) and the derivative in \(Z\) is \(-1\)
modulo \(l\). Hensel's lemma gives all the local assertions.

Work now over \(\mathbb C\). Over the affine elliptic
curve \(E^\circ\) with coordinates \(x=Z/a^2,\ y=H/a^3\)
our equation reads
\[
        a^2(x-1)s=a^3y+a-U^2+5rW^2.
\]
Over \(x\ne1\) we have an affine space bundle, in fact
a product. The two points with \(x=1\) have \(y^2+y=1\),
so \(a^3y+a\ne0\) for integral \(a>0\). Over each such
point we have the product of a line with the smooth
quadric \(U^2-5rW^2=a^3y+a\), consisting of two points
in the ternary case. This proves smoothness also at the
two exceptional fibres by the derivatives in \(U,W\).
The open product is dense because the omitted fibres have
smaller dimension than any component of the hypersurface.
It follows that the hypersurface is geometrically integral.

In the ternary case a product \(B\times\mathbb A^1\)
would have \(B\) a smooth integral curve. The projection
to \(E^\circ\) is constant on each affine line, since a
map from a line extends into the complete elliptic curve
and is constant by Riemann--Hurwitz. The induced map
\(B\to E^\circ\) is surjective and generically of degree
one by the general fibre. A birational morphism of smooth
curves is an open immersion, so this would give just
one line in each fibre, a contradiction.

In the quaternary case let \(V\) denote the threefold.
The two exceptional fibres form a smooth divisor \(D\)
consisting of two copies of \(\mathbb A^1\times\mathbb G_m\).
The complement has the cohomology of an affine curve.
The Gysin sequence gives
\(H^3(V,\Q)\cong H^1(D,\Q)\cong\Q^2\).
A product with a line has zero third cohomology by the
dimension theorem for smooth affine surfaces
\cite[Theorem~7.2]{Milnor103}. This proves the claim.
\end{proof}

\begin{corollary}
There is a decidable subring \(A\subset\Q\) in which
a density-one set of primes is invertible, such that
the same reduction works for \(s\in A\), one coordinate
\(U\in\mathcal D_L\) and all others in \(\Z\).
It also works for \(s\in\Z\), and for all variables
in \(\mathcal O_L\).
\end{corollary}
\begin{proof}
Invert all primes except the increasing computable list
of labels. At most \(O(\log x)\) labels are below \(x\),
by construction. The prime number theorem gives the
density assertion. Apply the equivalences, using the
integral point at every halting input. At each indicated
domain the parameter set is computably enumerable,
hence many-one complete.
\end{proof}

\begin{corollary}
At every label, including a halting label, there is no
solution with \(s\in\Z\) and all remaining coordinates
in \(\Q\). At a halting label the least possible degree
of \(U\) in \(L\) when all other variables are ordinary
integers is exactly two.
\end{corollary}
\begin{proof}
Use the elliptic projection over \(\Q\) and pass to
\(\Q_a\) only after obtaining \(Z=0\) and the two
possible levels. With \(s\) integral the right side
has order one and the left side has even order if
nonzero. This calculation over the rationals requires
no splitting in the tower. At a halting label
\(\sqrt{ap}\) has degree two since the primes are distinct.
\end{proof}

All results here concern the specific algebraic extension.
For a nonhalting input a point with \(s=-1/a\) always
exists over \(\Q\). For a halting input the exhibited
\(U\) is irrational. This leaves open the corresponding
question over three or four ordinary integers.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}